\documentclass[11pt]{amsart}
\usepackage[letterpaper,margin=1.08in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\usepackage[svgnames]{xcolor}
\usepackage{hyperref}
\hypersetup{colorlinks=true,allcolors=Navy,breaklinks=true,
  pdfauthor={Xiang Fan},
  pdfkeywords={Permutation polynomials, exceptional polynomials, prime fields, Witt vectors, minimum degree},
  pdftitle={A cubic bound on the size of prime fields in terms of the degree of non-exceptional permutation polynomials}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\title[A cubic bound on prime field sizes]
{A cubic bound on the size of prime fields in terms of the degree of non-exceptional permutation polynomials}
\author{Xiang Fan}
\address{School of Mathematics, Sun Yat-sen University, Guangzhou 510275, China}
\email{fanx8@mail.sysu.edu.cn}
\date{}
\begin{document}
\begin{abstract}
Let $p$ be prime. If a polynomial $f\in\mathbb F_p[X]$ of degree $d$ permutes $\mathbb F_p$ but only finitely many of its finite extensions, then $p\leqslant d(d^2-3d+4)/2-1$.
We lift a Frobenius trace identity to characteristic zero using local order bounds for minors of matrices of derivatives. Dividing these minors by their highest common powers of $p$ preserves information that would otherwise be lost when reduction modulo $p$ lowers the rank. As an application, we combine the bound with the earlier reduction of Guralnick and Zieve and a finite computation over $\mathbb F_{211}$ to show that the least degree of a nonlinear permutation polynomial over $\mathbb F_p$ is the smallest prime not dividing $p-1$, except when $p=7$, where it is $4$.
\end{abstract}
\maketitle

\section{Introduction}

A polynomial over a finite field is a \emph{permutation polynomial} if it induces a bijection on that field. It is \emph{exceptional} if it permutes infinitely many finite extensions of the field. If a non-exceptional permutation polynomial of degree $d$ exists over a finite field $\mathbb F_q$, a Weil-bound argument yields $q\leqslant d^4$ \cite[Theorem~1]{Gathen}, and refinements of this argument yield sharper quartic bounds (see \cite[Corollary~2.5 and Section~3.2]{AubryPerret} and \cite[Theorem~3.1 and Remark~3.4]{ChahalGhorpade}). The inequality $q+3-2d\leqslant\lfloor2\sqrt q\rfloor(d-2)(d-3)/2$ appears in \cite[Lemma~2.1]{MoretoSangroniz}, where it is attributed to Guralnick and Zieve. Over prime fields, our main result, Theorem~\ref{thm:cubic} below, lowers the order of growth of the bound in $d$ from quartic to cubic.

\begin{theorem}\label{thm:cubic}
Let $p$ be prime. If $f\in\mathbb F_p[X]$ is a non-exceptional permutation polynomial of degree $d$, then
\[
 p\leqslant d\binom{d-1}{2}+d-1=\frac{d(d^2-3d+4)}2-1.
\]
\end{theorem}

As an application, we determine the least degree of a nonlinear permutation polynomial over every prime field. For a prime $p$, let $\operatorname{md}(p)$ denote the least degree greater than one of a permutation polynomial over $\mathbb F_p$, and let $r(p)$ be the least prime not dividing $p-1$. A result of Guralnick and Zieve, presented in Moret\'o and Sangroniz \cite[Theorem~2.2 and the subsequent paragraph]{MoretoSangroniz}, establishes $\operatorname{md}(p)=r(p)$ outside the set $\{7,211,421,631,1051,1471,2311\}$ and shows that $7$ is an exception. We settle the other six cases.

\begin{theorem}\label{thm:minimum-degree}
For every prime $p$, $\operatorname{md}(p)=\begin{cases}
 4,&p=7,\\
 r(p),&p\ne7.
\end{cases}$
\end{theorem}

We prove Theorem~\ref{thm:minimum-degree} in Section~\ref{sec:minimum-degree}. The cubic bound in Theorem~\ref{thm:cubic} settles five of the six remaining cases; the last is settled by a finite computation ruling out permutation polynomials of degree $9$ over $\mathbb F_{211}$.

\begin{samepage}
By \cite[Section~4]{MoretoSangroniz}, for every prime $p\geqslant5$ the maximum order of a finite $p$-group admitting a faithful irreducible complex character vanishing on exactly $p^2-1$ conjugacy classes is $p^{\operatorname{md}(p)+1}$. Here the character is the trace of an injective representation on a nonzero finite-dimensional complex vector space with no proper nonzero invariant subspace. Theorem~\ref{thm:minimum-degree} gives the value $7^5$ if $p=7$, and $p^{r(p)+1}$ otherwise.
\end{samepage}

The starting point of the proof of Theorem~\ref{thm:cubic} is a simple observation about permutation matrices. Since $f$ permutes $\mathbb F_p$, for each $b\in\mathbb F_p$ such that $f(X)-b$ has distinct roots, Frobenius $x\mapsto x^p$ fixes exactly one root. The trace of its permutation matrix is one. The coordinate-sum map defines a one-dimensional quotient on which the permutation acts as the identity. Subtracting the trace on this quotient gives zero for the trace on the subspace of vectors whose coordinates sum to zero.

The \emph{fiber} over $v$ consists of the roots of $f(X)-v$, counted with multiplicity; it is a \emph{critical fiber} if a root is repeated, and $v$ is then a \emph{critical value}. We seek to extend this vanishing at individual values of $b$ to a trace identity between two fibers whose parameters can vary independently. We lift the polynomial to characteristic zero, preserving the critical values and root multiplicities, and derive a differential equation for evaluations on its roots (Section~\ref{sec:lift}). This trace identity implies exceptionality (Section~\ref{sec:trace-criterion}).

If the lifted trace is nonzero, we divide by the highest power of $p$ dividing it and reduce modulo $p$. To show that the resulting rational function is a polynomial, we vary the second fiber while keeping this reduction fixed and thereby rule out poles at finite values. We then obtain a contradiction by counting its zeros. Bounds on derivative minors, after division by common powers of $p$, and the pole-order gap at infinity force certain relations modulo $p$ to split according to critical values (Section~\ref{sec:heights}). Lifting these relations gives the required trace congruences (Sections~\ref{sec:relations} and~\ref{sec:proof}). For a related use of roots of unity in local root expansions, see \cite[\S4.2]{Wan}.

\section{Lifting and root evaluations}\label{sec:lift}

Linear permutation polynomials are exceptional. In odd characteristic, completing the square shows that a quadratic polynomial takes equal values at two distinct points. Over $\mathbb F_2$ the only quadratic permutation polynomials are $X^2+c$, which permute every finite extension. Put $n:=d-1$ and $M:=\binom n2$. For the proof of Theorem~\ref{thm:cubic}, we assume that $d\geqslant3$, that $f$ permutes $\mathbb F_p$, and that
\begin{equation}\label{eq:gap}
 p>dM+n,\qquad\text{so that}\qquad
 M<\frac{p+1-n}{d},\quad p-1\geqslant n^2,\quad
 \frac{pn-1}{d}<p-n .
\end{equation}
Indeed, $p\geqslant d(M+1)$, while $d(M+1)\geqslant dn$ and $d(M+1)\geqslant n^2+1$ for $d\geqslant3$. In particular, $p>d$. We may scale $f$ to be monic without changing its permutation behavior on any extension. We shall prove that it is exceptional.

The three auxiliary inequalities in \eqref{eq:gap} control local order gaps, Taylor denominators, and the degree of the polynomial obtained from the trace, respectively.

\subsection{Lifting the polynomial and its splitting field}
We need a characteristic-zero coefficient ring with algebraically closed residue field. Let $k:=\overline{\mathbb F}_p$ and $R:=W(k)$ be its \emph{$p$-typical Witt ring}. By the Witt-vector construction (see \cite[Ch.~II, \S\S4--6, especially Proposition~8, Theorem~3 and Proposition~10]{Serre}), $R$ is a complete discrete valuation ring of characteristic zero with maximal ideal $pR$ (so $p$ is a uniformizer) and residue field $R/pR=k$. For $v\in k$, write $[v]$ for its \emph{Teichm\"uller lift}, the image of $v$ under the multiplicative section $k\to R$ of the reduction map. Thus every element of $R$ has a unique expansion
\[
 \sum_{j\geqslant0}p^j[v_j],\qquad v_j\in k.
\]
The Frobenius automorphism of $R$ sends $[v]$ to $[v^p]$ and fixes $p$. Its fixed ring is $W(\mathbb F_p)=\mathbb Z_p$, as is seen by applying it to the expansion.

For $a\in k$, let $e_a$ be the multiplicity of $a$ as a root of $f(X)-f(a)$. The points with $e_a>1$ are the \emph{critical points}. Put $I_v:=\sum_{f(a)=v}(e_a-1)$. Since $p>d$, differentiating the first nonconstant term of $f(a+Y)$, of degree $e_a$, gives a nonzero term of degree $e_a-1$. Thus the multiplicity of $a$ in $f'$ is $e_a-1$, and $\sum_v I_v=n$.

We first construct a monic lift $F\in\mathbb Z_p[X]$ of $f$ that preserves the critical fibers. Specifically, for every $a$ with $e_a>1$, we require a point $a_*\in R$ reducing to $a$ and satisfying
\[
 F(a_*+Y)=[f(a)]+O(Y^{e_a}).
\]
Here $O(Y^{e_a})$ denotes a multiple of $Y^{e_a}$ (entrywise for vectors and matrices). In particular, coincident critical values must remain equal; arbitrary coefficient lifts need not have this property.

To construct $F$, use the multivariable form of Hensel's lemma: a solution of a square system of polynomial equations modulo $p$ with invertible Jacobian lifts uniquely to a solution with that reduction over a complete discrete valuation ring with uniformizer $p$. Indeed, given a solution modulo $p^h$, the correction modulo $p^{h+1}$ is obtained by solving a linear system over the residue field with this Jacobian; completeness gives the limit. The simple-root form is the special case of a single equation (see also \cite[Ch.~III, \S4, no.~5, Corollaries~1 and~2 to Theorem~2]{Bourbaki}).

Fix a lift in $\mathbb Z_p$ of the coefficient of $X^n$. The unknowns are the $n$ coefficients below degree $n$ and the lifted point $a_*$ for each critical point $a$. For a polynomial or power series $g(Y)$, write $\operatorname{Coeff}_{Y^j}(g(Y))$ for the coefficient of $Y^j$ in $g(Y)$. For vectors and matrices, coefficient extraction is applied entrywise. At each critical point $a$, the equations prescribe $\operatorname{Coeff}_{Y^0}(F(a_*+Y))=[f(a)]$ and $\operatorname{Coeff}_{Y^j}(F(a_*+Y))=0$ for $1\leqslant j<e_a$. There are $e_a$ equations at each critical point. Since $\sum_a(e_a-1)=n$, the total number of equations equals the number of unknowns. Reduction modulo $p$ gives the solution specified by $f$ and its critical points.

Consider the Jacobian at this solution. Differentiating $\operatorname{Coeff}_{Y^j}(f(A+Y))$ with respect to $A$ gives $(j+1)\operatorname{Coeff}_{Y^{j+1}}(f(A+Y))$. At $A=a$ this vanishes for $0\leqslant j\leqslant e_a-2$. For these equations, varying the $n$ coefficients by a polynomial $g$ of degree less than $n$ gives precisely the coefficients of $g(a+Y)$ below degree $e_a-1$. This is the Chinese remainder isomorphism
\[
 k[X]_{<n}\longrightarrow\bigoplus_{e_a>1}k[X]/(X-a)^{e_a-1},
\]
where the subscript $<n$ denotes polynomials of degree less than $n$. The ideals on the right are pairwise comaximal and their exponents sum to $n$. The remaining equation at $a$, with index $j=e_a-1$, has partial derivative $e_a\operatorname{Coeff}_{Y^{e_a}}(f(a+Y))\ne0$ with respect to the lifted point, evaluated modulo $p$, since $e_a\leqslant d<p$ and the coefficient is nonzero by the definition of $e_a$. This equation involves no other lifted point. Hence the Jacobian is block lower triangular with invertible diagonal blocks. Hensel's lemma gives unique lifts over $R$.

The Frobenius automorphism of $R$ permutes the equations and their prescribed reductions, since $f$ has coefficients in $\mathbb F_p$; it fixes the prescribed coefficient. Uniqueness therefore implies that it fixes $F$, so $F\in\mathbb Z_p[X]$. The coefficient of $Y^{e_a}$ is a unit by reduction, so the multiplicity is exactly $e_a$. The equality $\sum_a(e_a-1)=n$ accounts for all roots of $F'$, with multiplicity.

Let $t$ be an indeterminate, $L$ the splitting field of $f(X)-t$ over $k(t)$, and $G:=\operatorname{Gal}(L/k(t))$ its Galois group (over the algebraically closed constant field $k$). The polynomial is separable since no root of $f'$ maps to the indeterminate $t$. To lift the roots of $f(X)-t$, start with the $p$-adic completion of $R[t]_{(p)}$, where localization at $(p)$ inverts polynomials with nonzero reduction. This is a complete discrete valuation ring with uniformizer $p$ and residue field $k(t)$. Lift the separable minimal polynomial of a primitive element of $L/k(t)$ to a monic polynomial over this ring and adjoin a root. The resulting finite free algebra $\Lambda$ is complete with reduction $L$. Every element not divisible by $p$ is a unit (lift an inverse modulo $p$ and sum a geometric series). No nonzero element of this finite free algebra is divisible by every power of $p$, so every nonzero element is a power of $p$ times a unit. Thus $\Lambda$ is again a discrete valuation ring. This extension is \emph{unramified}: the uniformizer is unchanged and the residue extension is separable.

Two consequences of Hensel's lemma will be used. Embeddings of the residue extension $L/k(t)$ lift uniquely to the corresponding unramified rings, by lifting simple roots of the minimal polynomial (see \cite[Ch.~III, \S5, Theorems~2 and~3]{Serre}). In particular, every element of $G$ lifts to an automorphism of $\Lambda$ over the base ring. The substitution $t\mapsto t+X$ also extends to a Taylor homomorphism $\Lambda\to\Lambda[[X]]$, equal to the identity at $X=0$. The substitution is defined on the localization because the inverted denominators have unit constant terms after substitution, and extends to its $p$-adic completion by continuity; for the generator, solve its substituted minimal polynomial by comparing successive coefficients of $X$, using its unit derivative. This is the simple-root form of Hensel's lemma over the $X$-adically complete ring $\Lambda[[X]]$ (\cite[Ch.~III, \S4, no.~5, Corollary~1 to Theorem~2]{Bourbaki}). In characteristic zero, the coefficient of $X^b$ in the image of $a\in\Lambda$ is $\partial^ba/b!$, where $\partial:=d/dt$. By construction this belongs to $\Lambda$, even if $p\mid b!$.

Write $v_p$ for the $p$-adic valuation, normalized by $v_p(p)=1$, and use bars for reduction modulo $p$. Vectors and matrices are called \emph{constant} if their entries lie in $R$, or in $k$ after reduction.

\subsection{Evaluation and a differential equation}
We use polynomial evaluations as coordinates on the sum-zero space. Let $x_1,\ldots,x_d$ be the roots of $F(X)-t$ in $\Lambda$. For an $R$-algebra $S$ write $E_S:=\{y\in S^d:\sum_i y_i=0\}$. Put $q_i(X):=X^i-d^{-1}\sum_{\alpha=1}^d x_\alpha^i$ for $1\leqslant i\leqslant n$. By Newton's identities, the subtracted means depend only on the nonconstant coefficients of $F(X)-t$, so they belong to $\mathbb Z_p$. Evaluation of $1,q_1,\ldots,q_n$ gives a matrix with unit Vandermonde determinant, since the roots are distinct modulo $p$. Its first column spans $\Lambda(1,\ldots,1)$, and each remaining column has coordinate sum zero. Since $d$ is a unit, this gives the isomorphism
\[
 A:=(q_i(x_\alpha))\colon\Lambda^n\longrightarrow E_\Lambda.
\]
Extend $\Psi:=A^{-1}$ to $\Lambda^d$ by zero on $\Lambda(1,\ldots,1)$. The entries of column $\alpha$ of $\Psi$ are the coefficients of degrees $1,\ldots,n$ of the Lagrange polynomial
\[
 \frac{\prod_{\beta\ne\alpha}(X-x_\beta)}{\prod_{\beta\ne\alpha}(x_\alpha-x_\beta)}.
\]
Subtracting the mean affects none of these coefficients.

Over each coefficient ring $S$ used below, identify a column $q\in S^n$ with $\sum_i q^{[i]}q_i$, where $q^{[i]}$ denotes its $i$-th coordinate. This polynomial has degree less than $d$ and, by Newton's identities, mean zero on every fiber when the roots are counted with multiplicity. Let $J_v\subset R^n$ consist of the columns whose corresponding polynomials vanish at every root of $F-[v]$ (zero if $I_v=0$). For $I_v>0$ put
\[
 H_v:=\prod_{f(a)=v,\ e_a>1}(X-a_*)^{e_a-1},\qquad F'/d=\prod_{I_v>0}H_v.
\]
The monic polynomial $(F-[v])/H_v$ has simple roots with distinct reductions: we have removed all but one copy of each critical root, and the other roots lift by the simple-root form of Hensel's lemma. A polynomial vanishes on the fiber exactly when it is divisible by this monic polynomial. Thus $J_v=((F-[v])/H_v)R[X]_{<I_v}$, and the same description holds modulo $p$. Such polynomials have mean zero by evaluation on that fiber. In particular, $J_v$ has rank $I_v$.

To obtain the differential equation for $A$, use partial fractions with respect to the pairwise comaximal $H_v$ (sums over $I_v>0$). By the Chinese remainder theorem write $q'/F'=\sum_v h_v/H_v$ with $\deg h_v<I_v$, and set $Dq:=\sum_v(F-[v])h_v/H_v\in\sum_v J_v$. The difference $Fq'/F'-Dq=\sum_v[v]h_v/H_v$ has numerator of smaller degree than its denominator (or is zero), so $Dq$ is the polynomial part of $Fq'/F'$. For nonzero $q$ of degree $i$ it preserves degree and multiplies the leading coefficient by $i/d$. Thus the matrix of $D$ in the basis $(q_1,\ldots,q_n)$ is triangular with diagonal entries that are units, so $D$ is invertible over $R$. Since $D$ is invertible and its image lies in $\sum_v J_v$, we have $\sum_v J_v=R^n$. Since the ranks sum to $n$, the sum is direct. Let $P_v$ denote the associated projections (zero when $I_v=0$), so $\sum_v P_v=I$ and $P_vP_w=0$ for $v\ne w$, where $I$ is the identity matrix.

Differentiating $F(x_\alpha)=t$ gives $\partial x_\alpha=1/F'(x_\alpha)$. For constant $q$, the $\alpha$-th entry of $A'q$ is $q'(x_\alpha)/F'(x_\alpha)$. Evaluating the $v$-component $P_vDq=(F-[v])h_v/H_v$ at $x_\alpha$ introduces a factor $t-[v]$. Consequently
\begin{equation}\label{eq:system}
 A'=A(tI-B)^{-1}D,\qquad B:=\sum_{I_v>0}[v]P_v ,
\end{equation}
with $B,D\in M_n(R)$.

\section{A trace criterion for exceptionality}\label{sec:trace-criterion}

We call the fibers with parameters $t$ and $s$ the source and target fibers, respectively. Put $T:=t^p$. Since $f$ has coefficients in $\mathbb F_p$, the roots over $\bar t^p$ are $\bar x_\alpha^p$. By Hensel's lemma, lift them to the distinct roots of $F(X)-T$ and then to power series roots of $F(X)-s$ in $\Lambda[[s-T]]$. We call a root expressed as a formal power series or a Laurent series (a series with only finitely many negative powers) a \emph{branch}. Let $V(s)$ be the matrix of evaluations of the $q_i$ on these branches in the corresponding order. Set $V:=V(T)$, $V_g:=V(T+pg)$ for $g\in\Lambda$, and $\Phi:=\Psi V$. Thus $\bar V=\bar A^{(p)}$ (entrywise $p$-th power); both $A$ and $V$ are isomorphisms onto $E_\Lambda$. The matrix $\Phi$ expresses the columns of $V$ in the basis given by the columns of $A$.

By uniqueness of the lifts, the action of $G$ permutes the rows of $A$ and $V$ in the same way, so the permutations cancel in $\Psi V$. Thus $G$ fixes $\Phi$. If a constant linear combination of its entries is divisible by $p^h$ in $\Lambda$, dividing by $p^h$ and reducing gives an element of $L^G=k(t)$.

We seek $\operatorname{tr}(\Psi V_g)=0$ for all $g\in\Lambda$. We first describe the local behavior of the two fibers.

\subsection{Local expansions}\label{sec:local-expansions}
At $v\in k$ put $t=[v]+u^N$, where $N$ is the least common multiple of the multiplicities in the fiber. At a lifted root $b$ of multiplicity $e$, write $F(b+Y)-[v]=Y^e U(Y)$ with $U(0)$ a unit. Since $k$ is algebraically closed and $p\nmid e$, first lift an $e$-th root of the reduction of $U(0)$ to $R$ by Hensel's lemma, then solve for the coefficients of an $e$-th root of $U(Y)$ recursively, using the unit derivative. Invert the series $YU(Y)^{1/e}$, which has unit linear coefficient, and substitute the $e$ distinct $e$-th roots of $u^N$. This gives the $e$ branches near $b$, with constant term $b$ and first nonconstant term in degree $N/e$. The $e$ coefficients of $u^{N/e}$ are units with pairwise distinct reductions. Thus all branches lie in $R[[u]]$. They form $e$-cycles under $u\mapsto\zeta_Nu$ for a primitive $N$-th root $\zeta_N$; this cyclic action fixing $t$ is the \emph{local inertia action}.

Reducing the branches realizes the splitting field $L$ inside $k((u))$. This embedding of $L$ lifts to $\Lambda\hookrightarrow\widehat{R((u))}$ by the same simple-root argument: the target ring is the $p$-adic completion of $R((u))$, with residue field $k((u))$. Here $R((u))=R[[u]][u^{-1}]$. In this ring the derivative $\partial$ acts as $N^{-1}u^{1-N}d/du$. Write $\nu_v$ for \emph{Laurent order}: for a series $\sum_j a_j u^j$ it is the infimum of $j/N$ over the indices with $a_j\ne0$. For vectors, take the minimum coordinate order. The Laurent order assigns order one to $t-[v]$. Unlike a discrete valuation, on the completed ring it may take the value $-\infty$; at zero it is $+\infty$. Modulo $p^h$ the ring is $(R/p^hR)((u))$, so every nonzero series has a least exponent. Dividing by a common $p$-power preserves lower bounds, since zero coefficients remain zero. For integral $Z$ and $a\geqslant0$, we have $\nu_v(p^a Z\bmod p^{a+1})=\nu_v(\bar Z)$.

To express the target branches in $u^p$, choose $g_v\in\Lambda$ by $T+pg_v=[v^p]+(t-[v])^p$; this parameter reduces to $\bar t^p$. The branches for $V_{g_v}$ are obtained by applying Witt Frobenius to the source coefficients and substituting $u^p$ for $u$: they solve the lifted equation and have the prescribed reductions, which identify them uniquely. For $C_v:=V_{g_v}|_{u=0}$ we have
\begin{equation}\label{eq:local}
 V_{g_v}=C_v+\text{terms of order at least }p/d,\qquad
 \ker C_v=J_{v^p}.
\end{equation}
Indeed, the target parameter is $[v^p]+u^{Np}$, so nonconstant terms have order at least $p/e\geqslant p/d$; the constant terms are the roots over $[v^p]$. The kernel descriptions over $R$ and $k$ both give rank $n-I_{v^p}$ for $C_v$, so its rank is unchanged modulo $p$.

For a root in an $e$-cycle, its $e-1$ differences from the other roots in that cycle all have order $1/e$; differences from roots in other cycles are units of order zero. The Lagrange formula for $\Psi$ therefore gives a pole of order at most $(e-1)/e$ in each column of this cycle. The sum of the columns in the cycle is invariant under the local inertia action and hence is a Laurent series in $u^N=t-[v]$. Its pole order is strictly less than one, so it is regular, that is, it has no negative powers of $u$. Since $C_v$ has identical rows within each cycle, $\Psi C_v$ is regular. The error in \eqref{eq:local} has order at least $p/d>1$, whereas the poles of $\Psi$ have order less than one. Thus $\Psi V_{g_v}$ is regular.

At infinity take $t=z^{-d}$ and work in $\widehat{R((z))}$, with $\nu_\infty(z)=1/d$ and the analogous conventions. Hensel's lemma applied to $z^dF(z^{-1}y)=1$ at $z=0$, where $y^d=1$, gives the branches $x(\zeta z)$ for $x(z)=z^{-1}+O(1)$ and $\zeta^d=1$. The coefficients of $x(z)$ lie in $\mathbb Z_p$ by uniqueness of the lift with $y=1$ at $z=0$. Thus the target branches are $x(\zeta^p z^p)$ by their prescribed reductions. In the Lagrange formula the denominator has order $-n/d$ and the coefficient of $X^i$ in the numerator has order at least $-(n-i)/d$. Since $q_i$ is monic of degree $i$, we obtain
\begin{equation}\label{eq:infty}
 \Psi=O(z),\qquad V_i=z^{-pi}\big(\lambda_i+O(z^p)\big),\qquad
 \lambda_i:=(\zeta^{-pi})_\zeta ,
\end{equation}
where $V_i$ is column $i$ of $V$. Thus $\Phi$ has pole order at most $(pn-1)/d$.

\subsection{From the trace identity to exceptionality}\label{sec:arithmetic}
At an \emph{unramified value} $b\in\mathbb F_p$, that is, a value that is not critical, the source and target evaluations are regular at $t=[b]$. Since $[b]^p=[b]$, at this value $V$ is $A$ with rows permuted by Frobenius on the reduced roots. The permutation fixes exactly one root, so $\operatorname{tr}\Phi$ vanishes at $t=[b]$ even before reduction. There are at most $n$ critical values by $\sum_v I_v=n$, hence at least $p-n>0$ such values $b$.

To deduce exceptionality it suffices to establish the stronger identity
\[
 \operatorname{tr}(\Psi V_g)=0\qquad(g\in\Lambda)
\]
with the target parameter allowed to vary. Suppose this identity holds.

Fix an unramified $b\in\mathbb F_p$ and label the roots over $[b]$. Let $A_Y$ evaluate on the branches over $[b]+Y$ with those constant terms, and let $\Pi_\pi$ permute rows by the Frobenius permutation $\pi$ of the reduced roots over $b$. For each constant $g\in\mathbb Z_p$ the assumed trace identity holds. Specializing at $t=[b]$, all series are regular and their branch labels agree by Hensel uniqueness; the identity becomes $\operatorname{tr}(A_0^{-1}\Pi_\pi A_Y)=0$ for $Y=pg$. This power series must vanish identically: otherwise, at nonzero $Y$ of sufficiently large $p$-adic valuation, its first nonzero term would have strictly smaller valuation than every later term, since all coefficients are integral.

Reduce the identity modulo $p$. Then the target branches at $s=b+Y$ realize the splitting field $L$ with $t$ renamed $s$. The automorphism of $k((Y))$ that raises coefficients to their $p$-th powers and fixes $Y$ fixes $s$ and permutes the roots by $\pi$ (their distinct constant terms determine the branches). It restricts to an automorphism of the splitting field and normalizes $G$, the subgroup fixing $k(s)$. The reduced trace identity is an algebraic identity in this splitting field. The source matrix $\bar A_0$ has entries in $k$ and is fixed by $G$. For $\gamma\in G$, applying $\gamma$ to the target evaluations permutes their rows by $\Pi_\gamma$. All these branches are regular at $b$, so on setting $Y=0$ we obtain
\[
 \operatorname{tr}(\bar A_0^{-1}\Pi_\pi\Pi_\gamma\bar A_0)
 =\operatorname{tr}(\Pi_\pi\Pi_\gamma|_{E_k})=0.
\]
Thus the trace vanishes on $E_k$ for every permutation in $G\pi=\pi G$. On the full $d$-dimensional permutation space the trace is the number of fixed roots, while the line $k(1,\ldots,1)$ contributes one. Thus every permutation in this coset has a number of fixed points congruent to one modulo $p$. Since $p>d$, the number is exactly one.

Take any positive integer $a\equiv1\bmod\operatorname{ord}(\pi)$ and any $c\in\mathbb F_{p^a}$. Embed the same splitting field at $s=c+u^N$, where $N$ is the least common multiple of the multiplicities over $c$, using the local expansions already constructed in characteristic $p$. The automorphism of $k((u))$ raising coefficients to their $p^a$-th powers and fixing $u$ fixes $s$ and permutes the roots. On $k(s)$ it agrees with the $a$-th power of the earlier coefficient Frobenius. The quotient of these two automorphisms of the splitting field therefore fixes $k(s)$, so the coefficient automorphism at $c$ induces a permutation in the coset $G\pi^a=G\pi$. There is a fixed branch. Its constant coefficient is fixed by the $p^a$-power map and hence lies in $\mathbb F_{p^a}$; evaluating $f$ on that coefficient gives $c$. This argument also works when $c$ is a critical value, because the roots have power series with no negative exponents at finite values. Thus $f$ is surjective, and hence bijective, on $\mathbb F_{p^a}$ for every such $a$. There are infinitely many of them, proving exceptionality.

It remains to establish the trace identity under \eqref{eq:gap}.

\section{Local orders and heights}\label{sec:heights}

We will control traces through pairings of derivative rows with target evaluations. Since reduction can lower the rank of the rows, we remove common powers of $p$ from their minors before estimating the orders of the reductions.

\subsection{Orders of derivative minors}\label{sec:minors}
Fix an arbitrary row $\ell\in R^{1\times n}$, put $m:=\ell\Psi$, and let $W\subset E_\Lambda^*$ be the $\Lambda$-module generated by $\partial^b m$ for $b\geqslant0$.

We choose a basis of $W$ in which the factors of $p$ responsible for the loss of rank modulo $p$ are explicit. The coordinates of the exterior product (wedge) of $r$ rows are their $r\times r$ minors. This product is nonzero modulo $p$ exactly when the reduced rows are linearly independent. Its Laurent order is the minimum order of those minors. Since $d$ is a unit, the sum-zero space and its dual are direct summands via constant projections. Their exterior orders can equally be computed in root coordinates or in a constant basis.

If $m\ne0$, write $m=p^{s_1}w_1$ with $s_1\geqslant0$ and at least one coordinate of $w_1$ a unit in $\Lambda$. If $m=0$, the basis is empty. Suppose the first $i$ derivative rows $m,\ldots,\partial^{i-1}m$ have a basis $p^{s_1}w_1,\ldots,p^{s_i}w_i$, obtained by subtracting earlier basis rows from each successive derivative row. The $w_a$ are independent modulo $p$ and $s_1\leqslant\cdots\leqslant s_i$. Extend the $w_a$ to a basis of $E_\Lambda^*$, which is possible because some $i\times i$ minor of the matrix with rows $w_1,\ldots,w_i$ is a unit. Differentiate the last basis row $p^{s_i}w_i$. The resulting row is congruent to $\partial^im$ modulo the module generated by the first $i$ derivatives: differentiating the earlier derivatives in the expression for the last row stays in that module, as do the terms arising from differentiation of their coefficients.

In the extended basis, every coordinate of this new row is divisible by $p^{s_i}$. Since $s_a\leqslant s_i$, its first $i$ coordinates can be eliminated using the old basis rows. If the remainder is nonzero, divide out its highest common power $p^{s_{i+1}}$. This gives a new row $w_{i+1}$ independent of the preceding rows modulo $p$, with $s_{i+1}\geqslant s_i$. If the remainder is zero, the old module is stable under differentiation, so no later derivative enlarges it. There are at most $n$ independent rows. For $1\leqslant r\leqslant\operatorname{rank}_\Lambda W$, put $S_r:=\sum_{i\leqslant r}s_i$ and
\[
 \omega_r:=p^{-S_r}m\wedge\partial m\wedge\cdots\wedge\partial^{r-1}m
          =w_1\wedge\cdots\wedge w_r .
\]
Set $S_0:=0$ and $\omega_0:=1$. Subtracting earlier rows does not change a wedge, which proves the displayed equality. In particular, $p^{S_r}$ is the exact highest power dividing all the original minors: at least one coordinate of $\omega_r$ is a unit.

Put $b_r:=\binom r2$, $\tau_r:=\binom{r+1}2$. For $r\geqslant1$ the orders of $\omega_r$ and its reduction are at least
\[
 \beta_{v,r}:=\begin{cases}-(r-\tfrac12)I_v& (v\ne\infty),\\ b_r+\tau_r/d&(v=\infty).\end{cases}
\]
On an inertia cycle of length $e$, a column of $\Psi$ is fixed by $u\mapsto\zeta_N^e u$, so is a Laurent series $c(w)$ in $w=u^{N/e}$. The other columns are $c(\xi^j w)$ for $0\leqslant j<e$, where $\xi=\zeta_N^{N/e}$. For $0\leqslant h<e$ the Fourier combination
\[
 \frac1e\sum_{j=0}^{e-1}\xi^{-hj}c(\xi^j w)
\]
retains exactly the terms with exponents congruent to $h$ modulo $e$, by the sum of a geometric progression. This change of basis and its inverse have coefficients in $R$, since $p\nmid e$. It preserves minimum exterior orders and commutes with differentiation.

At a finite $e$-cycle, each column of $\Psi$ has order at least $-(e-1)/e$. The invariant combination is a power series in $t-[v]$, so its derivatives with respect to $t$ remain regular. For Fourier label $h$, $1\leqslant h<e$, the order is at least $(h-e)/e$. Relabeling by $h\mapsto e-h$ gives the bounds $-h/e$, one for each nontrivial residue class. The derivative with respect to $t$ lowers order by at most one and preserves the residue class of the exponent. In a minor involving the first $r$ derivative rows, each column occurs at most once, so its pole contribution is at most $r-1+h/e$ for a nontrivial combination and zero for an invariant one. Summing the possible contributions over all cycles, and using
\[
 \sum_{h=1}^{e-1}(r-1+h/e)=(r-\tfrac12)(e-1),
\]
gives the lower bound $-(r-\tfrac12)I_v$.

At infinity the invariant column is zero because $\Psi(1,\ldots,1)=0$. The other Fourier columns have positive exponents of $z$, by \eqref{eq:infty}, in distinct nonzero classes modulo $d$. Their least possible exponents are $1,\ldots,d-1$. Since $\partial=-z^{d+1}(d/dz)/d$, taking one derivative increases the order by at least one. In a minor of $a$ distinct derivative rows of indices $b_1,\ldots,b_a$, the sum of the contributions of the $a$ distinct nontrivial columns is therefore at least $\tau_a/d$ and that of the derivatives at least $\sum_i b_i$. In particular, the first $r$ rows give the lower bound $b_r+\tau_r/d$.

The Laurent coefficients below these bounds are zero in $R$, not merely divisible by $p$. They remain zero after division by $p^{S_r}$ and reduction modulo $p$, proving the estimates for $\omega_r$ and $\bar\omega_r$.

\subsection{Height bound}\label{sec:height-bound}
An \emph{exterior representative} of a subspace is the wedge of a basis, with value $1$ for the zero space. A \emph{place} $w$ of $L$ over a value $v$ (including infinity) is a discrete valuation of $L$, up to normalization, lying over the valuation of $k(t)$ at $v$. Let $\operatorname{ord}_w$ have value group $\mathbb Z$, and let $e_w$ be its \emph{ramification index}, namely the order under $\operatorname{ord}_w$ of $t-v$ (or of $1/t$ if $v=\infty$). Thus $\nu_w:=\operatorname{ord}_w/e_w$ is normalized on the base, as in the local expansions. On a vector or an exterior vector we take the minimum of its coordinate orders in a constant basis; this is unchanged by an invertible constant change of basis. Define the \emph{height} $\operatorname{ht}$ of a subspace of $E_L$ or its dual, with exterior representative $\eta$, as
\[
 -\frac{1}{[L:k(t)]}\sum_w e_w\nu_w(\eta).
\]
There are only finitely many nonzero summands. The product formula for nonzero elements $a\in L$ is $\sum_w e_w\nu_w(a)=0$. To see the formula directly, take the field norm of $a$ to $k(t)$: at $v$ the order of the norm is $\sum_{w\mid v}e_w\nu_w(a)$, since the finite residue extensions of the algebraically closed field $k$ are trivial (in the Galois norm each place contributes $e_w$ conjugates). The sum of orders of a nonzero rational function over all finite values and infinity is zero by factoring numerator and denominator. This proves the required product formula (see also \cite[Theorem~1.4.11]{Stichtenoth}).

Changing a basis multiplies $\eta$ by a nonzero scalar, so the product formula makes the height independent of the basis. To see that it is nonnegative, choose one nonzero exterior coordinate $c$ of $\eta$. At every place, $\nu_w(\eta)\leqslant\nu_w(c)$; hence the weighted sum defining the height, with its minus sign, is at least zero by the product formula for $c$.

The height of a subspace equals that of its annihilator. In constant dual bases, put a row basis matrix of the first space in the form $(I\ H)$ by choosing a nonzero minor and permuting coordinates. A column basis matrix of its annihilator is then $\binom{-H}{I}$. The two identity blocks have sizes $r$ and $n-r$, respectively. Expanding the identity rows or columns shows that their maximal minors correspond up to signs by taking complementary index sets. Thus the minima of their orders agree at every place. Changing either basis does not affect its height.

The order of $\bar\omega_r$ is the same at every place over $v$: the Galois group $G$ acts transitively on these places, permutes the root coordinates of the derivative rows and commutes with differentiation. It therefore preserves the minimum order of the minors. Since the residue fields are $k$, the degree formula for a finite separable extension (\cite[Theorem~3.1.11]{Stichtenoth}) gives $\sum_{w\mid v}e_w=[L:k(t)]$. Hence the height of the row space is simply $-\sum_v\nu_v(\bar\omega_r)$. Summing the lower bounds $\beta_{v,r}$ gives
\begin{equation}\label{eq:orders}
 -\sum_v\nu_v(\bar\omega_r)+\sum_v\big(\nu_v(\bar\omega_r)-\beta_{v,r}\big)
 =(r-\tfrac12)n-\beta_{\infty,r}\leqslant M .
\end{equation}
Subtracting the middle expression in \eqref{eq:orders} from $M$ gives $(n-r)(d(n-r)-r)/(2d)\geqslant0$. The first term on the left is the height and each summand in the second term is nonnegative by the local bounds. Thus both the height and, separately, the excess $\nu_v(\bar\omega_r)-\beta_{v,r}$ at each value $v$ are at most $M$.

\subsection{Specialization of subspaces}\label{sec:specialization}
A subspace can be specialized at a place even when its chosen basis has poles. The \emph{specialization} of a subspace at $w$ is obtained by reducing, in the residue field $k$, its vectors whose coordinates have nonnegative order at $w$. Concretely, choose a basis matrix and a nonzero maximal minor of least order. Make the corresponding columns the identity by row operations, as above. Every other entry is now a ratio of minors by Cramer's rule and has nonnegative order. In the resulting matrix $(I\ H)$, a linear combination is integral exactly when its coefficients are integral, by the identity columns. Thus the reduced rows are a basis of the specialization. Equivalently, reduce the wedge divided by the chosen minor. The matrices $(I\ H)$ and $\binom{-H}{I}$ show that specialization preserves dimension and commutes with annihilators.

For $1\leqslant r\leqslant\operatorname{rank}_\Lambda W$, write $\iota_y\omega:=\omega(y,\cdot,\ldots,\cdot)$ for \emph{contraction} of an alternating form by a vector. For a wedge of rows it has the explicit formula
\[
 \iota_y(w_1\wedge\cdots\wedge w_r)
 =\sum_{i=1}^r(-1)^{i-1}(w_i y)\,
   w_1\wedge\cdots\wedge\widehat{w_i}\wedge\cdots\wedge w_r,
\]
where the hat means omission. If the rows are independent, the wedges with one row omitted are independent (extend the rows to a basis); the contraction is zero precisely when $y$ is annihilated by every row. Thus, for $y\in E_R$, a sufficient condition for $\bar y$ to belong to the specialization of the annihilator of $\bar w_1,\ldots,\bar w_r$ is
\[
 \nu_v(\iota_{\bar y}\bar\omega_r)>\beta_{v,r}+M.
\]
Indeed, by \eqref{eq:orders} the order of a least-order nonzero coordinate of $\bar\omega_r$ is at most $\beta_{v,r}+M$. Divide by that coordinate and reduce at the place. The contraction then vanishes, so $\bar y$ belongs to the specialization of that annihilator. Equivalently, the test holds if $\nu_v(p^a\iota_y\omega_r\bmod p^{a+1})>\beta_{v,r}+M$ for any integer $a\geqslant0$: removing $p^a$ in this quotient gives exactly the reduced contraction. Strict inequality is needed for vanishing in the local residue field.

\subsection{Evaluated subspaces of small height}\label{sec:evaluated-spaces}
For any $k$-subspace $K\subset k^n$, write $\bar VK$ for the $L$-span of its evaluated columns. The local expansions in Section~\ref{sec:local-expansions} give both the orders of its exterior representatives and its specializations.

Let $\Delta(K)$ be the set of degrees of the nonzero polynomials represented by columns of $K$. The \emph{leading vector} of a nonzero Laurent column of finite order is the coefficient of its least-order term. To calculate the exterior order, divide each column by the power of $u$ or $z$ corresponding to its least exponent, then wedge the resulting regular columns. If their leading vectors are independent, the resulting wedge has a nonzero constant term. The order of the original wedge is then the sum of the column orders, and the specialization is the span of the leading vectors. Eliminating leading coefficients gives a basis with one polynomial of each degree in $\Delta(K)$: the coefficient of $X^i$ embeds the quotient of the polynomials of degree at most $i$ in $K$ by those of smaller degree into $k$. At infinity, by \eqref{eq:infty}, the corresponding evaluated columns have orders $-pi/d$ and leading vectors proportional to $\bar\lambda_i$ for $i\in\Delta(K)$. These vectors are independent: they are distinct columns of the Fourier matrix on the $d$-th roots of unity, since $p\nmid d$. Hence the exterior order is $-p\sum_{i\in\Delta(K)}i/d$.

At a finite value $v$, put $\delta_v(q):=\min_{f(a)=v^p}\operatorname{ord}_a(q)/e_a$ for $q\ne0$, where $\operatorname{ord}_a(q)$ is the multiplicity of $X-a$ in $q$. In the residue field we may use the target branches from \eqref{eq:local}, since $V_{g_v}$ and $V$ have the same reduction. For a target branch with constant term $a$ above $v^p$, the difference between the branch and $a$ has order $p/e_a$. Substituting this branch into $q$ multiplies that order by $\operatorname{ord}_a(q)$, so the minimum order of $\bar Vq$ is $p\delta_v(q)$. Here $0\leqslant\delta_v(q)<1$, since otherwise $(f-v^p)\mid q$ although $\deg q<d$.

For each value of $\delta_v$ attained on nonzero elements of $K$, take the quotient of the subspace with at least that value by the subspace with strictly larger value, including zero in both subspaces. Lifts of bases of these quotients together form a basis of $K$. The leading vectors corresponding to each quotient are independent: cancellation of a nontrivial linear combination would place the polynomial in the subspace of larger values. For different values, use the local inertia action: substitution $u\mapsto\zeta_Nu$ multiplies the coefficient of $u^m$ by $\zeta_N^m$, while permuting the branch coordinates. Thus a leading vector with $\delta_v(q)=\delta$ lies in the eigenspace indexed by $pN\delta\bmod N$. These indices are distinct because $0\leqslant N\delta<N$ is an integer and $p\nmid N$. Leading vectors from different such eigenspaces are independent of one another. All leading vectors are thus independent. Among these leading vectors, the invariant ones are exactly those with $\delta=0$, namely the nonzero evaluations $\bar C_vq$. Hence the invariant part of the specialization is $\bar C_vK$.

These local orders have a useful consequence: if $\operatorname{ht}(\bar VK)\leqslant M$, then $K=\bigoplus_v(K\cap\bar J_v)$. To see this, put $K'=\bigoplus_v(K\cap\bar J_v)\subset K$. For any $k$-subspace of $k^n$, $G$ acts on the evaluations of its constant columns by permuting root coordinates; the resulting height is the negative sum of exterior orders over base values. For any finite $v$, the subspace of $K$ of positive $\delta_v$ (together with zero) is $K\cap\bar J_{v^p}$, which is contained in $K'$. At this finite value $v$, a basis of $K'$ constructed as above extends to a basis of $K$ by adding only columns of order zero. By independence of the leading vectors, the two exterior orders agree at every finite $v$.

If $K'\ne K$, then $\Delta(K')\subsetneq\Delta(K)$: the number of distinct degrees equals the dimension, since each degree quotient has dimension at most one. The order at infinity for $\bar VK'$ is therefore larger than that for $\bar VK$ by at least $p/d$ (every nonzero polynomial represented by a column in $k^n$ has mean zero, hence positive degree). In the height sum the finite orders cancel, and this increase at infinity decreases the height by at least $p/d$. Hence
\[
 0\leqslant\operatorname{ht}(\bar VK')\leqslant\operatorname{ht}(\bar VK)-p/d\leqslant M-p/d<0.
\]
This calculation also covers $K'=0$, with the empty wedge interpreted as $1$. The contradiction proves $K=K'$.

\section{Lifting differential relations}\label{sec:relations}

We study columns whose pairings with the rows of $W$ are divisible by a given power of $p$. We will prove that the resulting modules have bases in $R^n$, are stable under $P_v$ and $pD$, and admit lifts of reduced monic polynomials of the same degree.

\subsection{Taylor estimates}
We use two changes of the target parameter, $t^p+pg$ and $(t+X)^p$. For the unital $\Lambda$-algebra $\mathcal B$ generated by the $P_v$ and $pD$, we claim
\begin{equation}\label{eq:variation}
 V^{-1}V_g\in I+p\mathcal B D,\qquad
 V^{-1}V((t+X)^p)\in X^p(TI-B)^{-1}D+\mathcal B[X]\pmod {X^{p+1}} .
\end{equation}
Put $\mathfrak a=\mathcal B\cap pM_n(\Lambda)$. Since $\Lambda$ is a discrete valuation ring, the submodule $\mathcal B\subset M_n(\Lambda)$ is finite free; write $\rho=\operatorname{rank}_\Lambda\mathcal B=\dim_L(\mathcal B/p\mathcal B)\leqslant n^2$. Smith normal form writes $\mathcal B$ as the span of some ambient basis vectors multiplied by powers of $p$. Hence $\mathfrak a^h\subset\mathcal B\cap p^hM_n(\Lambda)\subset p\mathcal B$ for large $h$. Thus $\mathfrak a/p\mathcal B$ is a nilpotent ideal. It is proper because the identity matrix does not lie in $pM_n(\Lambda)$, so its dimension is at most $\rho-1$. Its nonzero powers strictly decrease, since equality of two consecutive nonzero powers would persist under multiplication by the ideal, contradicting nilpotence. This gives $\mathfrak a^\rho\subset p\mathcal B$ and hence $\mathfrak a^{n^2}\subset p\mathcal B$.
Differentiate the equation for $V(s)$ obtained from \eqref{eq:system} with $t$ replaced by $s$. Differentiating an inverse factor $(sI-B)^{-b}$ increases $b$ by one; differentiating the evaluation matrix introduces one further inverse factor followed by $D$. Induction shows that $V^{-1}V^{(a)}(T)$ (with derivatives taken in $s$) is an integer linear combination of products
\[
 (TI-B)^{-b_1}D\cdots(TI-B)^{-b_c}D,\qquad b_i\geqslant1,\quad \sum b_i=a .
\]
The factors $(TI-B)^{-b}=\sum_v(T-[v])^{-b}P_v$ belong to $\mathcal B$ for $b\geqslant1$. Multiplying by $p^{a-1}$ supplies $c-1$ factors $pD$ and $a-c$ factors $pI$, all in $\mathfrak a$, followed by the last $D$. The resulting product therefore belongs to $\mathfrak a^{a-1}\mathcal B D$. For $a\geqslant1$, count multiples of powers of $p$ in $a!$:
\[
 v_p(a!)=\sum_{m\geqslant1}\left\lfloor\frac a{p^m}\right\rfloor
 \leqslant\left\lfloor\frac{a-1}{p-1}\right\rfloor .
\]
The inequality follows by writing $a$ in base $p$: the sum is $(a-s_p(a))/(p-1)$, where the digit sum $s_p(a)$ is at least one. Since $p-1\geqslant n^2$, grouping the $a-1$ ideal factors in blocks of $n^2$ gives at least $v_p(a!)$ factors of $p$ inside $\mathcal B D$, by $\mathfrak a^{n^2}\subset p\mathcal B$. Consequently the Taylor coefficient $C_a:=V^{-1}V^{(a)}(T)/a!$ satisfies $p^{a-1}C_a\in\mathcal B D$.

Substituting $s-T=pg$ in the Taylor series, we find that each nonconstant term belongs to $p\mathcal B D$. The integral Taylor coefficients of $V(s)$ ensure $p$-adic convergence, and $\mathcal B D$ is closed by Smith normal form, proving the first inclusion. For the second inclusion, substitute $s-T=(t+X)^p-T$. The coefficients of degrees $1,\ldots,p-1$ in this difference are divisible by $p$. Modulo $X^{p+1}$, the term $X^p$ of $s-T$ contributes only through the linear term $C_1(s-T)$, giving $X^p(TI-B)^{-1}D$. All remaining contributions have coefficients in $\mathcal B$, by the estimate for $p^{a-1}C_a$.

\subsection{Constant modules and degree-preserving lifts}\label{sec:lifting-relations}
For each constant row $\ell$, use the notation $m,W,s_i,w_i,\omega_r$ of Section~\ref{sec:minors}. For an integer $j\geqslant0$ put $Q_j(\ell):=\{q\in\Lambda^n: WVq\subset p^j\Lambda\}$, abbreviated $Q_j$, and let $K_j$ be the image of $Q_j\cap R^n$ in $k^n$. Each $Q_j$ contains $p^j\Lambda^n$ and is therefore free of rank $n$. Call such a module \emph{constant} if it has a $\Lambda$-basis in $R^n$.

For $h\geqslant0$ put $r_h:=\#\{i:s_i<h\}$.

\pagebreak[3]
\begin{lemma}\label{lem:lattice}
For every constant row $\ell\in R^{1\times n}$ and $j\geqslant0$, the module $Q_j=Q_j(\ell)$ is constant and stable under $\mathcal B$. Every monic polynomial in $K_j$ has a monic lift of the same degree in $Q_j\cap R^n$.
\end{lemma}

\begin{proof}
Fix $\ell$ and induct on $j$. For $j=0$, $Q_0=\Lambda^n$ is constant and stable under $\mathcal B$, and monic polynomials lift by lifting their lower coefficients. In the induction step, constancy and stability under $pD$ come first. Constancy allows us to apply the height bound to the reduced space; specialization supplies the corrections for projection stability and degree-preserving lifting.

\smallskip
\noindent\emph{Constancy of $Q_j$.}
Put $U=Q_{j-1}$. By definition, multiplication by $p^h$ increases the $p$-adic valuation of each pairing with $WV$ by $h$ (with the valuation of zero understood as $+\infty$). In particular,
\[
 Q_j\cap p^h\Lambda^n=p^hQ_{j-h}\qquad(0\leqslant h\leqslant j).
\]
For $h=1$ this gives $Q_j\cap p\Lambda^n=pU\subset Q_j\subset U$.

Since $W$ is stable under $\partial$, for $y\in VQ_j$ and $w\in W$ we have $w\partial y=\partial(wy)-(\partial w)y\in p^j\Lambda$. Thus $VQ_j$ is derivative-stable. For $q\in Q_j$, put $y=\operatorname{Coeff}_{X^p}((Vq)(t+X))$. Since $p!y=\partial^p(Vq)\in VQ_j$ and $v_p(p!)=1$, we have $py\in VQ_j$. Applying $V^{-1}$ and using $Q_j\cap p\Lambda^n=pU$, we obtain $y\in VU$. Expanding $q$ in a constant basis of $U$ shows that the Taylor coefficients of $q(t+X)$ lie in $U$. The second inclusion in \eqref{eq:variation} expresses $V^{-1}y$ as $(TI-B)^{-1}Dq$ plus an element of $U$, because $U$ is stable under $\mathcal B$. Hence $(TI-B)^{-1}Dq\in U$, and multiplication by $TI-B\in\mathcal B$ gives $Dq\in U$. Together with the first inclusion in \eqref{eq:variation}, this gives
\[
 pU\subset Q_j\subset U_*=U\cap D^{-1}U,\qquad
 (V_g-V)U_*\subset pVU .
\]
Thus $pD Q_j\subset Q_j$ and $V_gQ_j\subset VQ_j$. The module $U_*$ is also constant. Indeed, write $U$ as the extension to $\Lambda$ of its constant $R$-module. The intersection $U\cap D^{-1}U$ is the kernel of the map $q\mapsto(q,Dq)$ into two copies of $\Lambda^n/U$. Since $D$ is constant, this kernel is obtained from the corresponding kernel over $R$ by extension of scalars: $\Lambda$ is torsion-free, hence flat over the discrete valuation ring $R$ (\cite[Ch.~I, \S2, no.~4, Proposition~3(ii)]{Bourbaki}), so tensoring with it preserves kernels. Smith normal form over $R$ then gives a constant basis for $U_*$.

For a constant $q\in U_*$,
\[
 H_q:=\overline{p^{1-j}mVq}\in k(t),\qquad
 \partial(Vq)=pt^{p-1}V(TI-B)^{-1}Dq\in pVU\subset VQ_j .
\]
Replacing $V$ by $V_{g_v}$ does not change $H_q$, since $mVU\subset p^{j-1}\Lambda$ and $(V_{g_v}-V)U_*\subset pVU$. The local regularity of $\Psi V_{g_v}$ shows that $H_q$ has no pole at any finite $v$. Hence $H_q$ is a polynomial of degree at most $(pn-1)/d<p$ by \eqref{eq:infty}; the bounds survive division by the common $p$-power. All derivatives of $Vq$ of positive order lie in $VQ_j$ by derivative stability, so the Leibniz rule gives $\partial^b(mVq)\equiv(\partial^bm)Vq\bmod p^j$: the other terms pair a row in $W$ with a column in $VQ_j$.

In a constant basis $(q_i^*)$ of $U_*$, membership of $\sum c_iq_i^*$ in $Q_j$ is therefore equivalent to $\sum\bar c_i\partial^bH_{q_i^*}=0$ for all $b$. Since each polynomial has degree less than $p$, its Taylor expansion uses only factorials invertible in $k$. The equations say that $\sum\bar c_iH_{q_i^*}(t+X)=0$ in $L[X]$. Translating the indeterminate gives $\sum\bar c_iH_{q_i^*}(Y)=0$ in $L[Y]$, with the $\bar c_i$ treated as coefficients. Comparing powers of $Y$ gives a system of linear equations with coefficients in $k$, rather than $L$. The coefficients $c_i$ need not be constant: the test uses the rows of $WV$, not derivatives of the $c_i$. The solution space of this system over $L$ is therefore spanned by vectors over $k$. Lift a $k$-basis of that kernel to constant columns and adjoin $pU_*$; these generate $Q_j$. Smith normal form over $R$ gives a constant basis.

\smallskip
\noindent\emph{The reduced spaces.}
For $0\leqslant h\leqslant j$, the basis $p^{s_i}w_i$ of $W$ gives the following conditions on $y\in E_\Lambda$ for membership in $VQ_h$:
\[
 w_i y\in p^{\max(h-s_i,0)}\Lambda\quad(1\leqslant i\leqslant\operatorname{rank}_\Lambda W).
\]
The $w_i$ extend to a basis of $E_\Lambda^*$, so the divisibility conditions are independent coordinate conditions. Reducing modulo $p$ imposes just the vanishing of the first $r_h$ coordinates: conversely any vector satisfying those reduced conditions lifts by taking those coordinates to be zero. The reduced space is therefore the annihilator of $\bar w_1,\ldots,\bar w_{r_h}$. By constancy of $Q_h$, it is also $\bar VK_h$ (in the notation of Section~\ref{sec:evaluated-spaces}). The height of $\bar VK_h$ equals that of the row space represented by $\bar\omega_{r_h}$ and is thus at most $M$ by \eqref{eq:orders}. If $r_h=0$, the space is all of $E_L$ and has height zero.

Applying the decomposition proved in Section~\ref{sec:evaluated-spaces} to $K_j$ now gives
\[
 K_j=\bigoplus_v(K_j\cap\bar J_v).
\]

\smallskip
\noindent\emph{Lifting the projections and degrees.}
Both the projection and degree assertions follow from the same correction argument. We use the specialization test of Section~\ref{sec:specialization} to choose corrections in $p^hQ_{j-h}$, preserving divisibility and reduction for $h>0$.

For $q\in Q_j\cap R^n$, $0<h<j$ and $r=r_{j-h}>0$ we have
\begin{equation}\label{eq:contraction}
 \iota_{V_g q}\omega_r\equiv0\pmod {p^{h+1}}
\end{equation}
since $V_gq\in VQ_j$, so $w_i V_gq\in p^{j-s_i}\Lambda\subset p^{h+1}\Lambda$ for $i\leqslant r$, and the contraction formula applies. More generally, let $Y$ be a sum-zero vector with $p$-integral local coefficients (not necessarily of nonnegative Laurent order), satisfying the same congruence. Suppose $\nu_v(Y-p^hy)\geqslant p/d$ for some $y\in E_R$. By linearity, $\iota_Y\omega_r-p^h\iota_y\omega_r=\iota_{Y-p^hy}\omega_r$ has order at least $\beta_{v,r}+p/d$. Modulo $p^{h+1}$ the first contraction vanishes, so the bound holds for $p^h\iota_y\omega_r\bmod p^{h+1}$. Since $p/d>M$, the specialization test with $a=h$ places $\bar y$ in the specialization of the annihilator of the first $r$ reduced rows, namely $\bar VK_{j-h}$. If $r=0$, this conclusion is automatic because the specialized space is the full space.

For $\bar q\in K_j\cap\bar J_{v^p}$ we seek a lift in $Q_j\cap J_{v^p}$. Choose a constant lift $q\in Q_j$ maximizing the divisibility of $C_vq$ by $p$, truncated at $j$. The reduced kernel condition ensures that this maximum lies in the finite range $1,\ldots,j$. If it is $h<j$, take $Y=V_{g_v}q$ and $y=p^{-h}C_vq$ in the preceding test. The required conditions are \eqref{eq:contraction} and \eqref{eq:local}. The vector $\bar y$ is fixed by inertia because the rows of $C_v$ agree within each cycle, so it belongs to $\bar C_vK_{j-h}$ by the description of finite specializations. Choose a constant $q'\in Q_{j-h}$ such that $\bar C_v\bar q'=\bar y$. Then $q-p^h q'$ is still a lift in $Q_j$, and
\[
 C_v(q-p^hq')=p^h(y-C_vq')\in p^{h+1}R^d,
\]
contradicting maximality. We conclude that $C_vq\in p^jR^d$.

Write $q=P_{v^p}q+(q-P_{v^p}q)$ in the direct sum of the $J_w$. The map $C_v$ annihilates the first component and is injective modulo $p$ on the complementary summands, since $\ker\bar C_v=\bar J_{v^p}$. Successive reduction and division by $p$ therefore give $q-P_{v^p}q\in p^jR^n\subset Q_j$. Thus $P_{v^p}q$ is a lift in $Q_j\cap J_{v^p}$. Choose such lifts for a basis of $K_j=\bigoplus_v(K_j\cap\bar J_v)$. Together with $pU=Q_j\cap p\Lambda^n$ they generate $Q_j$, since their reductions span its image in $L^n$. Each projection preserves $pU$ by induction and acts as the identity or zero on each of the chosen lifts. This proves stability under the projections and, together with stability under $pD$, under $\mathcal B$.

At infinity, the same correction eliminates unwanted higher-degree terms. Fix a monic $\bar q\in K_j$ of degree $i$ and choose a constant lift $q\in Q_j$ of least degree $a$. If $a>i$, its leading coefficient $c=q^{[a]}$ is divisible by $p$; put $h=v_p(c)>0$. By \eqref{eq:infty},
\[
 z^{pa}Vq=c\lambda_a+O(z^p).
\]
Indeed, after multiplication by $z^{pa}$, the contribution of every lower-degree term is divisible by $z^p$. If $h<j$, use the preceding test at infinity with $Y=z^{pa}Vq$ and $y=p^{-h}c\lambda_a$. The congruence \eqref{eq:contraction} for $g=0$ is preserved by multiplication by $z^{pa}$. The test then places $\bar\lambda_a$ (a nonzero scalar multiple of $\bar y$) in the specialization of $\bar VK_{j-h}$. This specialization is spanned by the $\bar\lambda_b$ for $b\in\Delta(K_{j-h})$; their Fourier independence implies $a\in\Delta(K_{j-h})$. By induction there is a monic $q'\in Q_{j-h}\cap R^n$ of degree $a$. If $h\geqslant j$, instead take $q'=q_a$, since $p^jR^n\subset Q_j$. In both cases $cq'\in Q_j\cap pR^n$. Subtracting $cq'$ cancels exactly the leading term of $q$ without changing $\bar q$, contradicting minimality of $a$. Therefore $a=i$, and its leading coefficient reduces to one; dividing by this unit gives a monic lift.
\end{proof}

\section{Proof of the cubic bound}\label{sec:proof}

We pass from individual row-column pairings to traces. The pole-order gap at infinity isolates the last nonzero row of a matrix satisfying a trace relation, and the degree assertion of Lemma~\ref{lem:lattice} permits its exact elimination.

\pagebreak[3]
\begin{lemma}\label{lem:separate}
For $j\geqslant0$ the module
$\mathcal I_j:=\{Z\in M_n(R):\operatorname{tr}(Z\Phi)\in p^j\Lambda\}$
is generated as an $R$-module by the matrices $q\ell$, where $\ell\in R^{1\times n}$ and $q\in Q_j(\ell)\cap R^n$.
\end{lemma}
\begin{proof}
Each such matrix belongs to $\mathcal I_j$, since $\operatorname{tr}(q\ell\Phi)=\ell\Phi q=mVq$. Conversely, for a nonzero $Z\in\mathcal I_j$, let $\ell$ be its last nonzero row, in position $i$. Writing the trace as the sum of the pairings of row $a$ of $Z\Psi$ with column $a$ of $V$, we see from \eqref{eq:infty} that
\[
 z^{pi}\operatorname{tr}(Z\Phi)=m\lambda_i+O(z^{p+1}).
\]
Indeed, the error in the $i$-th column has an extra factor $z^p$, and every column of smaller index contributes an additional factor divisible by $z^p$; all rows of $Z\Psi$ have order at least that of $z$. The left side is divisible by $p^j$, coefficientwise in the integral series ring. Differentiating $b$ times (with respect to $t$) therefore gives
\[
 (\partial^b m)\lambda_i\in p^j R[[z]]+z^{p+1+db}R[[z]].
\]

Use the derivative rows of Section~\ref{sec:minors} for this $\ell$ and put $r=r_j$. If $r>0$, expand the contraction of the wedge of the first $r$ derivative rows by $\lambda_i$. The factor paired with $(\partial^bm)\lambda_i$ is, up to sign, the wedge with row $\partial^bm$ omitted. Its coordinates are divisible by $p^{S_{r-1}}$ since a wedge of $r-1$ rows from $W$ expands in wedges of distinct basis rows $p^{s_a}w_a$, and the sum of their exponents is at least $S_{r-1}$. The estimate at infinity for arbitrary derivative indices gives order at least $b_r-b+\tau_{r-1}/d$ for this wedge.

In this case, write $(\partial^bm)\lambda_i=p^jA_b+R_b$ with $A_b\in R[[z]]$ and $R_b\in z^{p+1+db}R[[z]]$ for $0\leqslant b<r$. Let $\eta_b$ be the wedge with row $\partial^bm$ omitted and with sign $(-1)^b$. The preceding divisibility gives
\[
 \begin{aligned}
 p^{-S_r}\sum_{b=0}^{r-1}R_b\eta_b
   &=\iota_{\lambda_i}\omega_r-p^{j-S_r}\sum_{b=0}^{r-1}A_b\eta_b,\\
 p^{j-S_r}A_b\eta_b&\in p^{j-s_r}R[[z]]
   \quad\text{coordinatewise}.
 \end{aligned}
\]
The normalized remainder in the first line is therefore integral as a difference of integral vectors; its summands need not be integral separately. Before normalization, each term $R_b\eta_b$ has order at least
\[
 \frac{p+1+db}{d}+b_r-b+\frac{\tau_{r-1}}d
 =\beta_{\infty,r}+\frac{p+1-r}{d}.
\]
The coefficients below this bound vanish in $R$, so dividing the sum by $p^{S_r}$ preserves the bound. Consequently $\nu_\infty(\iota_{\lambda_i}\omega_r\bmod p^{j-s_r})\geqslant\beta_{\infty,r}+(p+1-r)/d$. As $s_r<j$, reduction further modulo $p$ retains the bound. Since $(p+1-r)/d>M$ by \eqref{eq:gap}, the specialization test of Section~\ref{sec:specialization} applies to $y=\lambda_i$. The annihilator is $\bar VK_j$ by the reduced-space description in the proof of Lemma~\ref{lem:lattice}. At infinity its specialization is spanned by $\bar\lambda_a$ for $a\in\Delta(K_j)$ (Section~\ref{sec:evaluated-spaces}). Hence $i\in\Delta(K_j)$ by Fourier independence. The same holds when $r=0$, since then $K_j=k^n$. By Lemma~\ref{lem:lattice}, take a monic $q\in Q_j(\ell)\cap R^n$ of degree $i$. Subtracting $q\ell$ eliminates the last row, introduces no higher row and stays in $\mathcal I_j$. Repeating this elimination proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cubic}]
Fix $j\geqslant0$ with $I\in\mathcal I_j$. Lemmas~\ref{lem:lattice} and~\ref{lem:separate} make the $\Lambda$-span $\Lambda\mathcal I_j$ a left $\mathcal B$-module: each generator $q\ell$ is sent by left multiplication to a column in the scalar extension of $Q_j(\ell)$ paired with the same row. Differentiating $\Psi A=I$ and using \eqref{eq:system} yields $\partial\Psi=-(tI-B)^{-1}D\Psi$ on $E_\Lambda$ (and both sides vanish on $\Lambda(1,\ldots,1)$). Hence the functional $Z\mapsto\operatorname{tr}(Z(tI-B)^{-1}D\Phi)$ takes this module into $p^j\Lambda$: on $q\ell$ it equals $-(\partial m)Vq$. Taking $Z=C(tI-B)$ for $C\in\mathcal B$ is allowed because the module contains $I$ and $C(tI-B)\in\mathcal B$. This gives $\operatorname{tr}(CD\Phi)\in p^j\Lambda$. Since $V^{-1}V_g-I\in p\mathcal B D$ by \eqref{eq:variation}, cyclicity of trace now gives
\[
 \operatorname{tr}(\Psi V_g)\equiv\operatorname{tr}\Phi\pmod{p^{j+1}}
 \qquad(g\in\Lambda).
\]

Suppose now $\operatorname{tr}\Phi\ne0$ and take $j=v_p(\operatorname{tr}\Phi)$. By the choice of $j$ and $G$-invariance, the normalized reduction $\overline{p^{-j}\operatorname{tr}\Phi}$ is a nonzero element of $k(t)$. At each finite value, use $g=g_v$ in the congruence; the regularity of $\Psi V_{g_v}$ proves that the reduction has no pole there. At infinity, the bound in \eqref{eq:infty} still holds after division and reduction. The normalized reduction is therefore a nonzero polynomial of degree at most $(pn-1)/d$.

At an unramified $b\in\mathbb F_p$, division by $p^j$ commutes with specialization at $t=[b]$ in the integral local power series. Since $\operatorname{tr}\Phi$ vanishes there by Section~\ref{sec:arithmetic}, its normalized reduction has at least $p-n$ zeros, contradicting \eqref{eq:gap}. Therefore $\operatorname{tr}\Phi=0$, and the congruence for all $j$ gives $\operatorname{tr}(\Psi V_g)=0$. The trace criterion of Section~\ref{sec:arithmetic} now proves exceptionality, as required.
\end{proof}

\section{The minimum degree of nonlinear permutation polynomials}\label{sec:minimum-degree}

For the proof of Theorem~\ref{thm:minimum-degree}, we first rule out permutation polynomials of degree $9$ over $\mathbb F_{211}$. We use the following consequence of Hermite's criterion \cite[Theorem~8.1.7]{MullenWang}. If a polynomial $f$ permutes $\mathbb F_p$, then for every $1\leqslant j\leqslant p-2$,
\begin{equation}\label{eq:hermite-coefficients}
 \sum_{h\geqslant1}\operatorname{Coeff}_{X^{h(p-1)}}(f(X)^j)=0.
\end{equation}
Indeed, summing $f(x)^j$ over $x\in\mathbb F_p$ gives zero, while the sum of $x^m$ is $-1$ when $m>0$ is divisible by $p-1$ and zero otherwise (including $m=0$). In particular, a permutation polynomial of degree $d>1$ cannot have $d\mid p-1$: taking $j=(p-1)/d$ in \eqref{eq:hermite-coefficients} would force its leading coefficient raised to the $j$-th power to vanish.

\begin{lemma}\label{lem:degree9-F211}
There is no permutation polynomial of degree $9$ over $\mathbb F_{211}$.
\end{lemma}

\begin{proof}
By translating the input, scaling the output and subtracting the constant term, we may assume that a putative permutation polynomial has the form
\[
 f(X)=X^9+\sum_{i=1}^{7}a_iX^i,\qquad a_i\in\mathbb F_{211}.
\]
The translation eliminates the coefficient of $X^8$ since $9$ is invertible. Treating the $a_i$ as indeterminates, define the coefficient polynomials $H_j$ and the sum $S_{70}$ by
\[
 H_j:=\operatorname{Coeff}_{X^{210}}(f(X)^j)\quad(24\leqslant j\leqslant30),
 \qquad S_{70}:=\sum_{h=1}^{3}\operatorname{Coeff}_{X^{210h}}(f(X)^{70}).
\]
Since $210\leqslant9j<420$ for $24\leqslant j\leqslant30$ and $9\cdot70=630$, \eqref{eq:hermite-coefficients} requires
\[
 H_{24}=H_{25}=\cdots=H_{30}=S_{70}=0.
\]
The coefficient polynomials $H_j$ have the following explicit expressions, with integer coefficients reduced modulo $211$:
\begin{equation}\label{eq:F211-H-formula}
 H_j=\sum_{\substack{u_2,\ldots,u_8\geqslant0,\ \sum_{i=2}^8u_i\leqslant j\\
                      \sum_{i=2}^8i u_i=9j-210}}
       \frac{j!}{(j-\sum_{i=2}^8u_i)!\prod_{i=2}^8u_i!}
       \prod_{i=2}^8a_{9-i}^{u_i},
\end{equation}
where the indices are integers. This is the multinomial expansion of the indicated coefficient.

The substitution $f(X)\mapsto s^{-9}f(sX)$ for $s\in\mathbb F_{211}^*$ preserves the permutation property and sends $a_i$ to $s^{i-9}a_i$. Since $2$ generates $\mathbb F_{211}^*$, choosing representatives modulo squares and cubes, and using the residual scaling by $-1$ when $a_7\ne0$, we may assume
\[
 (a_7,a_6)\in
 (\{1,2\}\times\{0,1,\ldots,105\})\cup(\{0\}\times\{0,1,2,4\}),
\]
using the least nonnegative integer representatives of field elements.

Using \eqref{eq:F211-H-formula}, we solve the seven equations $H_j=0$ ($24\leqslant j\leqslant30$) by computer over $\mathbb F_{211}$. For each choice of $a_7,a_6,a_5,a_4,a_2$ allowed by the normalization, we solve the linear equations $H_{24}=0$ and $H_{25}=0$ successively for $a_3$ and $a_1$ (taking all $a_1$ if $H_{25}$ vanishes identically), and impose the other five equations. This exhaustive calculation gives exactly three solutions, listed in the order $(a_7,a_6,\ldots,a_1)$:
\begin{equation}\label{eq:F211-three-tuples}
 \begin{gathered}
 (0,0,0,0,0,0,0),\\
 (1,0,141,0,119,0,11),\qquad(2,0,142,0,108,0,176).
 \end{gathered}
\end{equation}
For each tuple in \eqref{eq:F211-three-tuples}, repeated multiplication gives $0,0,1$ as the respective coefficients of $X^{210},X^{420},X^{630}$ in $f(X)^{70}$. Thus $S_{70}=1$, contrary to \eqref{eq:hermite-coefficients}. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:minimum-degree}]
The monomial $X^{r(p)}$ permutes $\mathbb F_p$, so $\operatorname{md}(p)\leqslant r(p)$. By the result of Guralnick and Zieve \cite[Theorem~2.2]{MoretoSangroniz}, it suffices to consider the seven primes listed in the introduction. Suppose $d=\operatorname{md}(p)<r(p)$, and choose a permutation polynomial $f$ of degree $d$ over $\mathbb F_p$. The proof of the cited theorem uses the fact that the least degree of a nonlinear exceptional polynomial over $\mathbb F_p$ is $r(p)$. In our range $d<r(p)\leqslant p$, we have $f'\ne0$. If $f$ were exceptional in our sense, the only factors of $f(X)-f(Y)$ over $\mathbb F_p$ that remain irreducible over an algebraic closure would be scalar multiples of $X-Y$, as required in the cited theorem. Indeed, any other such factor defines a curve meeting the diagonal in only finitely many points. The Weil bound would then give distinct arguments with equal $f$-values over every sufficiently large finite extension. Hence a permutation polynomial of degree $d$ is non-exceptional, and Theorem~\ref{thm:cubic} gives
\[
 p\leqslant \frac{d(d^2-3d+4)}{2}-1.
\]
The right-hand side increases with $d\geqslant2$. For $p\in\{421,631,1051,1471\}$, we have $r(p)=11$ and the bound at $d=10$ is $369<p$. For $p=2311$, we have $r(p)=13$ and the bound at $d=12$ is $671<p$. These five primes therefore satisfy $\operatorname{md}(p)=r(p)$. For $p=211$, we have $r(p)=11$ and the bound at $d=8$ is $175<211$, leaving only $d=9$ or $10$ under our assumption. Lemma~\ref{lem:degree9-F211} excludes degree $9$; degree $10$ is excluded by \eqref{eq:hermite-coefficients} since $10\mid210$. Finally, $X^4+3X$ permutes $\mathbb F_7$ (as noted in \cite{MoretoSangroniz}), whereas both $2$ and $3$ divide $6$, so $\operatorname{md}(7)=4$. This completes the proof.
\end{proof}

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}